\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,booktabs,enumitem,needspace}
\usepackage[hidelinks]{hyperref}
\setlist{leftmargin=1.8em,itemsep=1.2pt,topsep=2pt,parsep=0pt}
\allowdisplaybreaks[2]
\newcommand{\head}[1]{\par\Needspace{3.2\baselineskip}\medskip\noindent\textbf{#1}\quad\ignorespaces}
\newcommand{\secx}[2]{\par\Needspace{6\baselineskip}\section{#2}}
\newcommand{\opt}{\mathrm{OPT}}
\newcommand{\alg}{\mathrm{ALG}}
\newcommand{\EE}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\hypersetup{hidelinks,pdfauthor={Runtao Xie},pdftitle={Min-max heterogeneous weighted delivery}}
\begin{document}
\begin{center}
{\LARGE\bfseries A 3.98298-approximation for min--max\\[5pt] heterogeneous weighted delivery\par}
\medskip
{\large Runtao Xie\par}
{\small School of Mathematics and Statistics, Yunnan University\par}
{\small\href{https://orcid.org/0009-0006-2472-251X}{ORCID\enspace\texttt{0009-0006-2472-251X}}\par}
\end{center}
\begin{abstract}
We study pickup and delivery from a common depot with heterogeneous vehicle speeds and unit capacity. Each item must travel from its source to its destination with the same vehicle in a single uninterrupted trip. We give a deterministic polynomial-time approximation with ratio $199149/50000$. The algorithm constructs four families of orders for each interval of service heights. A marked assignment accounts for the cost of joining components to the depot. A bottleneck price controls the loss from restricting a circulation to an order compatible with two arms of a tour. The analysis charges each crossing of a random height boundary through a potential and keeps the actual loaded length shared by adjacent bands. The numerical part of the proof uses directed rational bounds on a compact two-dimensional domain.
\end{abstract}
\noindent\textbf{Keywords.} Pickup and delivery, heterogeneous routing, makespan, approximation algorithms.

\section*{Introduction}
In a finite symmetric metric $d$ let $o$ be the common depot and $d_u=d(o,u)$. Vehicle $i$ has speed $\lambda_i$, where $\lambda_1\ge\cdots\ge\lambda_k>0$ and $k\ge1$. A job $j$ has pickup $u_j$ and delivery $v_j$. Each job must be served exactly once, in that direction, with no interruption, transfer or simultaneous load. Empty travel and idle vehicles are allowed. We use shortest legs. Write
\[
 w_j=d(u_j,v_j),\qquad D_j=d_{u_j}+w_j+d_{v_j},\qquad
 \opt=\min_{(C_i)}\max_{1\le i\le k}d(C_i)/\lambda_i ,
\]
where $d(C_i)$ is total length and each $C_i$ is a closed tour at $o$. The \emph{height} $D_j$ lower bounds the length of any tour serving $j$. A graph with undirected lengths can be replaced by its shortest-path metric and each leg expanded after routing. Coincident sites and ties are allowed. Jobs of height zero can be done initially for free. If none of positive height remain we return time zero.

\head{Theorem 1.}
For binary rational distances and speeds the algorithm of Sections 1 and 3 returns a feasible schedule in deterministic polynomial time with
\[
                \alg\le\alpha\opt,\qquad \alpha=199149/50000=3.98298.
\]
The bound is uniform in the number of vehicles, the speed ratio, the number of distinct speeds and the number of reversals on any tour.

\head{Related work.}
For this common-depot min--max heterogeneous weighted delivery problem (MMHWD), Li, Yang, Lichen and Xie~\cite{jco} report ratios $134.4434(1+\delta)$ for small constant $\delta>0$ and $\phi+9/5-1/k$, with $\phi=\lambda_1/\lambda_k$. Theorem~1 improves the quoted uniform factor. The speed-sensitive bound is smaller when $\phi<\alpha-9/5+1/k$. The quoted comparison is based on the published abstract. With one vehicle the directed service requirement is related to the stacker crane problem~\cite{fhk,csx}. Fixed topology in~\cite{csx} is a different restriction. Taking $u_j=v_j$ recovers point visitation, for which H.~Li~\cite[Theorem 1.1]{hli} gives a factor of 6. We use no reduction from a directed item to two independently visited points.

\head{Proof strategy.}
We compute every block order before testing any time limit. A prefix argument converts failure of the integer algorithm into a strict inequality for every partition above one height. We may therefore choose a single random partition for the whole fleet. Within each block only the comparisons are grouped by optimal vehicle. The shared coefficients and the order parameter are fixed at block level. Sections 6--11 bound the cost on each vehicle, including the empty connections required when a height interval skips complete services. Section 12 aggregates descent and Section 13 states the resulting scalar test. Sections 14--15 give a computer-assisted proof of that test. Section 16 bounds bit complexity. All terminating decimals are exact rationals. Neither the random choices nor the numerical certificate are inputs to the routing algorithm.

\head{Algorithm 1 (outline).}
\begin{enumerate}
\item Sort vehicles by speed. Group jobs by height. For every interval of levels form the tree, its bottleneck prices, the two orientations in A, the marked assignment B, all orders in E and the two-arm matching U. Store the resulting service orders.
\item Binary search the time grid of Section 16. In each trial process the prefixes of levels in increasing order of size. Extend every reachable prefix by one stored order on a succeeding block and retain a best state as in Section 3.
\item At the least successful time recover the vehicle orders from the stored predecessors. Join consecutive services on a vehicle by direct empty legs and close each tour at the depot.
\end{enumerate}
\secx{01}{Block routes and a marked assignment}
Group equal positive heights into $m$ levels in decreasing order. Preprocess every block $(a,b]$ of consecutive levels, $0\le a<b\le m$. Denote its largest height by $U_{ab}$, total loaded length by $W$, and shortest constructed length by $C_{ab}$. Make distinct endpoint copies, contract each job pair and keep one depot. The direct edge cost between two nodes is the minimum distance between their copies, with witnessing ports. Write $T$ for a minimum spanning tree cost. Direct contracted costs need not obey the triangle inequality.

\head{Construction A.}
Match odd nodes of the tree at minimum cost $J$ in the shortest path metric of the contracted graph. Expand the matching and tree to port edges. Each job has equal parity at both ports. When both are odd, add an undirected job edge. When both are even, use a separate directed pair of service and reverse empty travel. Each remaining undirected component is even. Orient Euler circuits and also try reversing all of them. A correctly oriented service costs $w_j$. Replace a backwards traversal by reverse empty, service, reverse empty. Its cost is $3w_j$. Both directions together thus average $2w_j$ per job. Each graph is balanced and connected through the tree and the jobs.

\head{Construction B.}
Match deliveries to pickups, choosing either a direct empty move or a move via the depot. Let $P$ be its empty length, $X$ the jobs entered via the depot, $T_X$ the tree cost after merging $X$ with the depot. Set $B_*=\min(P+2T_X)$ over these marked assignments. Add each selected tree edge both ways to the assignment and services, using actual ports. Each merged job already touches the depot by an empty arc. From a directed Euler circuit read the services and shortcut intervening empty travel. Thus
\[
 C_{ab}\le\min\{2W+T+J,\ W+B_*\}. \tag{1}
\]

\head{Polynomial optimization.}
Use the distinct positive weights of a minimum tree with zero adjoined, $0=a_0<\cdots<a_h$. At threshold $a_j$ Kruskal gives the full graph's components. Let $n_j$ count nondepot components, $b_j(X)$ those meeting $X$, and $\delta_j=a_{j+1}-a_j$. Adding free depot edges to $X$ reduces the count by $b_j(X)$, hence
\[
 T_X=\sum_{j<h}\delta_j(n_j-b_j(X))=T-\sum_{j<h}\delta_j b_j(X).\tag{2}
\]
Use unit delivery supplies and pickup demands. Allow direct arcs and arcs from deliveries to a depot hub. Route flow leaving the hub down the nested components at thresholds $a_{h-1},\dots,a_0$ to each pickup. Charge real distances on the direct, return and final outbound arcs. Each parent link has a free arc of capacity the block size and, for a nondepot child, a parallel unit arc costing $-2\delta_j$. With $h=0$ use direct outbound arcs. Integral flow decomposes into assignment paths. Each used component earns its rebate once, so adding $2T$ to the minimum flow cost gives the required minimum.

\subsection*{Bottleneck prices and ordered circulation}
Give the depot highest priority, then use decreasing lexicographic key $(D_j,j)$. Let $\pi_j$ be the smallest possible largest edge on a contracted path from $j$ to any higher-priority node. At threshold $t$ each nondepot component contributes exactly one highest-priority representative, namely the surviving leader when components are merged by Kruskal in increasing order of weight. Job $j$ contributes while $t<\pi_j$. Integrating, and only counting components untouched by $X$ for the second bound, yields
\[
              \sum_j\pi_j=T,\qquad T_X\le\sum_{j\notin X}\pi_j.
\]
If a set $Y$ is connected by a comparison tree to one node of higher priority than all of $Y$, the sum of its prices is at most the tree cost. Delete edges longer than $t$. The component containing that node contributes no representative from $Y$, and every other component contributes at most one. Integrate again. Additional contracted nodes are allowed in the tree.

\head{Construction E.}
Define
\[
 p_j=\tfrac12+\frac{d_{v_j}-d_{u_j}}{2(w_j+\pi_j)}
\]
with value $1/2$ at zero denominator. The triangle inequality puts this in $[0,1]$. Enumerate the positive intervals between the distinct $p_j$, zero and one. For a common interior $\omega$, order jobs with $\omega<p_j$ by increasing key, then the rest by decreasing key. Use a unit-capacity min-cost circulation. A job's entrance-to-exit arc costs $w_j-2(w_j+\pi_j)$. Allow arcs from the depot to entrances, from exits to the depot, and from earlier exits to later entrances, at real empty distances. Removing the depot leaves a directed acyclic graph.

An integral circulation is a collection of ordered closed paths through the depot. If $X$ is served on these paths and their actual cost is $P_X$, add each omitted job with its reverse empty arc, then double $T_X$. Shortcutting gives
\[
 C_{ab}\le P_X+2\sum_{j\notin X}(w_j+\pi_j)=2(W+T)+\text{circulation cost}.\tag{2a}
\]
Paths from distinct groups combine in the same circulation at fixed $\omega$. We can therefore use expectations over one uniform $\omega$ without independence. The implementation uses the left endpoints with a strict comparison, which selects the same order throughout each open interval.

\head{Legality.}
A service always means one directed arc between its original endpoints. Port edges, shortest paths in auxiliary graphs and doubled trees describe empty travel. Only the order of marked loaded arcs is used in the final tour. In particular, a point passed in the middle of a loaded path cannot serve as a connection for another order.

\subsection*{A matching for two monotone arms}
\head{Construction U.}
Create two slots $a_j,b_j$ per job, each with a private depot copy. Let $c_{ij}$ be the direct contracted costs, with node 0 for the depot. Solve a general-graph minimum weight perfect matching on the following edges.
\begin{enumerate}
\item The internal edge $a_jb_j$ costs $2\pi_j$ and means omission.
\item If $i$ has lower key than $j$, link $b_i$ to either slot of $j$ at cost $c_{ij}$.
\item A slot links to its own depot copy at cost $c_{0j}$. Depot copies form a zero-cost clique.
\end{enumerate}
Omitting everything is feasible. Each retained job has degree two. Following the edge of slot $a_j$ strictly decreases the key or reaches the depot. Thus no component can avoid the depot. Splitting there gives closed paths. Conversely, vertex-disjoint job paths first increasing then decreasing in key can be embedded. Each job uses at most one edge towards a higher key, using $b_j$. The unused depot copies are even in number.

Choose actual ports on each link. Two links at the same port permit a round trip of length $2w_j$ containing the service. At distinct ports the two directions cost $w_j$ and $3w_j$. Choose the cheaper orientation independently per path. Add omitted jobs and patch exactly as for E. If the matching cost is $K$, then
\[
                            C_{ab}\le 2W+K. \tag{2b}
\]

\head{Reference orders.}
All candidates are computed before testing the time limit. We store every distinct order and use the shortest length $C_{ab}$ in the proof. In B merge exactly the marked jobs with the depot to preserve (2) as a cost identity. In E and U a patch may merge additional jobs already connected to the depot. This can only lower the bound.

\head{Notation.}
Write $[t]_+=\max(0,t)$. For a comparison group $g$ define $W_g$ as its real loaded length, $S_g$ as an upper bound on a feasible closed comparison route, and $L_g-W_g$ as an upper bound on a contracted connection to the depot. These two structures may differ. We use subscripts on construction costs. Plain letters $B,C$ in a convex combination refer only to weights. Every weight is shared by all groups of the same block.

\secx{02}{Group comparison}
\head{Lemma 1.}
Partition a block into groups. For each construction one may sum the following group bounds and take the best available comparison separately in each group.

For A, $T\le\sum_g(L_g-W_g)$. Assign each odd job of the algorithm tree to its group and add the depot to a group's parity list when necessary. On a comparison tree, process leaves, using a parent edge whenever the leaf requires odd degree and toggling its parent. The selected edges have the prescribed odd set. Decomposition and shortcutting in the contracted shortest path metric give cost at most $L_g-W_g$. Alternatively contract the loaded arcs of the comparison tour, list the required vertices once around the cycle, and use the cheaper alternating pairing. This costs at most $(S_g-W_g)/2$, including the two-vertex case with parallel edges. If a group has no parity requests, use the empty pairing. The union has exactly the required parity at the depot. Decomposing and shortcutting again proves the matching bound.

For B, a group can use the reverse of each service or the cyclic assignment from its comparison route at cost at most $W_g$ or $S_g-W_g$, then double its comparison connection. A segment of closed cost $h$ with depot legs $t,l$ can instead keep both depot moves in the assignment and double only its internal empty connections. The marked assignments combine because each path already has one node merged with the depot. Consequently, dropping group subscripts on lengths,
\[
 A_g\le L+(S+W)/2,\quad B_g\le2L+S-2W,\quad B_g\le3h-2t-2l-2W
\]
where the last option needs the stated segment. Both also admit $2L$.

For E and U, omitting an entire group costs at most $2L$ by the local price bound. Other comparisons give ordered paths or matching paths plus penalties. They combine by disjointness of the groups and by using the same $\omega$ in E. We may fix an option for each group before averaging in E. For any $0\le B\le .091$, $C=(1-5B)/2$, this gives
\[
 c_g=4B A_g+B B_g+C(U_g+E_g),\quad
 C_{ab}\le\sum_g c_g,\qquad \Delta_g=2L_g-c_g\ge0.\tag{3}
\]
First combine whole-block comparisons, then rearrange the sum by vehicle. An empty group can be assigned a positive comparison budget with actual cost zero.

\secx{03}{Contiguous splitting and the fleet}
For a proposed time $M$ let caps be $M\lambda_i$. In decreasing height order concatenate successive block routes with intermediate depot returns. At each level endpoint $b$ keep the lexicographically smallest state (vehicle index, distance used including return) obtained by extending a reachable state at $a<b$ with any stored order of $(a,b]$. Start at $(1,0)$. Greedily append the longest feasible prefix on each vehicle, skipping vehicles as necessary. With previous delivery $p$ (the depot at a new block or vehicle) the increment is
$d(p,u_j)+w_j+d_{v_j}-d_p\ge0$. Removing an initial or final part of a route never increases its closed length. Thus greedy covers at least as many jobs after each vehicle as any splitting. An earlier state can skip vehicles to simulate a later one, and less usage on the same vehicle dominates. Backtracking is feasible and the decision is monotone. Indeed the same split works with larger caps, and if greedy reaches the same last vehicle then it starts that vehicle with a suffix no longer than in this split. Intermediate depot returns may then be removed.

\head{Lemma 2.}
Set $s_i=\lambda_i\opt$, $M=\alpha\opt$. Let $\mathsf B$ start at zero with slope $\alpha s_i$ on $[i-1,i]$. In any chosen sequence of blocks let $P_t,N_t$ be cumulative cost and job count, $U_t$ nonincreasing height bounds. It suffices that integers $1=k_0\le k_1\le\cdots\le k$ satisfy
\[
 P_t+J_t\le\mathsf B(k_t),\qquad J_t=\sum_{j\le t}U_j(k_j-k_{j-1}).\tag{4}
\]
Renumber jobs in traversal order. At cumulative pickup and delivery distances $\ell_j,h_j$, let $A_j=d_{u_j}-\ell_j$, $E_j=h_j+d_{v_j}$. Here the cumulative distances include returns between blocks. An interval $[a,b]$ costs $A_a+E_b$, $A_1\le0$, $A_j+E_j=D_j$, $E_j\le P_t$ for $j\le N_t$. With $g_i$ jobs completed after vehicle $i$, $g_0=0$, each failure to finish gives
$\alpha s_i<A_{g_{i-1}+1}+E_{g_i+1}$. Induct on blocks, maintaining $g_{k_t}\ge N_t$ and, if unfinished, $\mathsf B(k_t)<J_t+E_{g_{k_t}+1}$. At zero use the first failure. Sum newly added failure inequalities. Each joining job is after $N_{t-1}$ and costs at most $U_t$. With no new vehicle retain the previous inequality. Falling short of $N_t$ contradicts (4).

Real $0=x_0\le x_1\le\cdots\le k$ suffice if each capacity increment exceeds or equals $C_t+U_t(x_t-x_{t-1})$. Round to $k_t=\max(1,\lceil x_t\rceil)$. With $\delta_t=1+x_t-k_t\ge0$, $\delta_0=0$, the excess fractional overhead over $J_t$ is $U_t\delta_t+\sum_{j<t}(U_j-U_{j+1})\delta_j\ge0$.

\secx{04}{Vehicle shares fixed before failure}
Fix an optimum with lengths at most $s_i$. On a shortest leg of length $c$ from $u$ to $v$ the height after travelling $\ell$ is
\[
                       2\min(d_u+\ell,d_v+c-\ell).
\]
The absolute slopes are two and the peak is $d_u+c+d_v$. An empty peak may exceed the highest service height $z_i$, zero on an idle car. Split at the highest-key service peak. Read both arms from the depot, reversing the second only for measuring lengths. Both end at height $z=z_i$.

For $0<v\le z$, define $m_-(v),m_+(v)$ as the minimum on each arm of $v$ and all doubled starting radii of jobs of height at least $v$ in arm order. Include the designated job on both arms. Let $m,H$ be the mean and maximum. Let $e(v)$ sum the total height decrease on each arm before its first qualifying true service peak. On an arm this equals distance to that peak minus half its height, or distance to the service start minus its radius. Thus
\[
 0\le m(v)\le H(v)\le v,\qquad 0\le e(v)\le s_i-z.
\]
These functions are nondecreasing and left continuous.

Use the target $\alpha$ from Theorem 1 throughout the failure argument. Put
\[
 h_0=1.73555,\quad\eta=\alpha-h_0=2.24743,\quad\alpha_0=3.983,\quad\eta_0=\alpha_0-h_0=2.24745.
\]
Write $\Delta=\alpha_0-\alpha=.00002$ and $\tau=.000038$. The two subscripted parameters serve only to measure the slack in the numerical comparison. With weights from (3) define
\[
 \mathcal K(a,m,H,z)=2a-H-B[a-3H+2m]_+-C[3z-2a-2H+m]_+ .
\]
For $0\le m\le H\le z\le a$ this lies between $a$ and $2a$. It is nonincreasing in $m,H,z$ separately, since the largest slope in $H$ is $-1+3B+2C=-2B$. Its slope in $a$ is at least $2-B$. For the lower bound increase $z,H,m$ in this order to $a$. The subscript $\circ$ specifies $B_\circ=.06888$, $C_\circ=.32780$. Fix the shares
\[
 y_i(v)=\frac{\mathcal K_\circ(s_i-e_i(v),m_i(v),H_i(v),z_i)}{\eta s_i}
 {\mathbf{1}}_{v\le z_i},\qquad Y(v)=\sum_i y_i(v).\tag{5}
\]
Use zero directly above $z_i$. A change at a tied height removes all jobs of that height only to its right. These nonincreasing left-continuous shares lie in $[0,1)$ and are independent of any later choice of boundaries.

\secx{05}{First failure}
Let $p_0=0$ and define fractional prefix labels
\[
 p_b=\min_{a<b}\min\{x\in[p_a,k]:\mathsf B(x)-\mathsf B(p_a)
                        -U_{ab}(x-p_a)\ge C_{ab}\},
\]
ignoring infinite predecessors and taking an empty minimum as infinite. Let $p(v)$ label the prefix of height at least $v$. Each nonempty inner set is compact. A finite final label can be traced back to zero, which suffices without any claim of dominance for fractional labels. Failure at $\alpha\opt$ implies $p_m=\infty$ by Lemma 2. Take the largest job height $R$ with $p(R)>Y(R)$. For $v>R$, $p(v)\le Y(v)$ by monotonicity of $Y$ between heights.

\head{Lemma 3.}
For arbitrary $u_0>\cdots>u_h=R$ starting above all heights, let $C_t$ be the cost on $[u_t,u_{t-1})$, zero for an empty block. Then
\[
 \mathsf B(Y(R))<\sum_t C_t+\sum_i Q_i,\qquad
 Q_i=\sum_{t=1}^{h} u_{t-1}\big(y_i(u_t)-y_i(u_{t-1})\big).\tag{6}
\]
Write $L_t$ for the cumulative right side through step $t$. For $t<h$ and $0\le x\le p(u_t)$ inductively bound $\mathsf B(x)+u_t(Y(u_t)-x)\le L_t$. Initially $x=0$. Put $U=u_{t-1}$ and $p=p(U)$. When $x\le p$ use the preceding inequality and decrease the price from $U$ to $u_t$ on the nonnegative balance. Otherwise $\mathsf B(x)-\mathsf B(p)-U(x-p)\le C_t$. Strict excess would attain the prefix earlier by continuity since the block height is at most $U$. Add the preceding inequality at $p$ and again decrease the price. Empty blocks use only the first case. At the last step the payment test at $x=Y(R)\ge p$ must be strictly below $C_h$, proving (6).

Set $p=s_{\max(1,\lceil Y(R)\rceil)}$, $A=\max(R,p)$. The fastest $Y(R)$ units of capacity include all $s_i>p$ and fill the rest at $p$. Hence
\[
 \mathsf B(Y(R))=\alpha\sum_i((s_i-p)_++p y_i(R))
 \ge\alpha\sum_{z_i\ge R}((s_i-A)_++A y_i(R)).\tag{7}
\]
If $p<R$ each retained term decreases by $\alpha(R-p)(1-y_i(R))$. Majorize block costs by groups from active vehicles, summing to $\sum_i C_i^*$. It suffices to contradict (6) in expectation by showing
\[
 \EE(C_i^*+Q_i)\le\alpha((s_i-A)_++A y_i(R))\qquad(z_i\ge R).\tag{8}
\]

\secx{06}{Records and omitted jobs}
\head{Lemma 4.}
On each arm consider a list of nontop jobs. Read from the depot and declare a record when its key exceeds all earlier listed keys. On the outward arm keep records in the first part of E, and on the returning arm those in the second part. Always keep the designated job if in this group. In travel direction the retained jobs form an ordered path whichever part contains the designated job. Shortcut between successive retained jobs. Let $\delta$ sum the height decreases over intervals from the first listed start to the last listed end on each nonempty arm list. For the nontop listed jobs $Y$,
\[
 \EE_\omega\left[2\sum_{\mathrm{omitted}}(w_j+\pi_j)\right]
                \le\sum_{j\in Y}\pi_j+2\delta .\tag{9}
\]
Let $p,q$ be ascending and descending distances of a record in arm order. Then $p+q=w_j$ and $p-q$ equals the change of radius. Its expected penalty is $\pi_j+2q$ by the choice of $p_j$, using complementary probabilities on the two arms. A zero denominator gives zero on both sides.

Group each record with its following run of nonrecords. Let $L$ be distance from the record peak to the end of the run, using $q$ for an empty run. The end is no higher than the peak. Hence total height decrease is at least $L$. Connecting the run to this higher-priority record by contraction and shortcutting costs at most $L-q-W'$, where $W'$ is the run's load. Its prices therefore sum to $\Pi'\le L-q-W'$. After subtracting prices in (9), the contribution is at most $2q+2W'+\Pi'\le2L$. The intervals are disjoint. Intervening unlisted jobs are allowed.

\head{Tightness.}
On a line with depot 0, jobs numbered $0,1,2,3$ are $(0,1),(1,0),(0,1),(1,2)$. In order $2,1,0,3$ only job 2 among the first three is a record. It is kept, all prices vanish, and the penalty is 4 at total decrease 2. With distinct lower heights take travel order $(0,N),(N-1,0),(0,N-2),(N,2N)$ for $N\ge4$. The ratio is $2-3/N$. This example applies to the given record selection rule.

\secx{07}{Sharing the loaded mileage}
Use every record on both arms for U, together with the designated job if present. The two lists yield a path increasing then decreasing in key, even if the larger final record takes the place of the designated job. Let $h$ bound the closed comparison route, $W$ be the group's load, $W_N,\Pi_N$ be sums on nonrecords, and $Q_r,\Pi_r$ the records' descending distance and prices excluding the designated job. Let $\delta_g$ denote the descent $\delta$ in Lemma 4. The run estimate $W'+\Pi'\le L-q$ in its proof implies
$Q_r+W_N+\Pi_N\le\delta_g$. Connecting retained jobs costs at most $h-W+W_N$. Thus
\[
 U_g\le h+W+W_N+2\Pi_N\le h+W+2\delta_g .\tag{10}
\]
E costs at most $h+\Pi_r+2Q_r+2W_N+2\Pi_N$. For a peak segment with depot legs $t,l$, connect all nontop jobs to the designated one along the segment. Then $\Pi_r+\Pi_N\le h-t-l-W$. Adding the two bounds cancels the same loaded length,
\[
 \tfrac12(U_g+E_g)\le1.5h-\tfrac12(t+l)+Q_r+1.5(W_N+\Pi_N)
 \le1.5h-\tfrac12(t+l)+1.5(h-z).\tag{11}
\]
The segment contains the designated peak. From the depot to this peak on each arm the sum of height decreases is the arm length minus $z/2$. The internal descent used here is therefore at most $h-z$, even if the closing legs use empty-leg cut points.

For an adjacent nonpeak group project the original tour of length at most $S$ by shortcutting. Use $\Pi_r+\Pi_N\le L-W$ from its comparison connection. The same sum gives $U_g+E_g\le2S+L+3\delta_g$, while $4A_g+B_g\le6L+3S$. Comparing each pair with its fallback establishes
\[
      \Delta_g\ge B[4L-3S]_++C[3L-2S-3\delta_g]_+ .\tag{12}
\]
This remains true with empty branches retained in the upper budget. If $W(v)$ is load at height at least $v$, the load in $[v,V)$ is precisely $W(v)-W(V)$. A service used as a connection in another band counts there only as empty travel.

\head{Peak segment.}
Assume $t\ge l$ and drop the longer depot leg from the connection, giving $L=h-t$. By Section 2, $4A_g+B_g\le9h-6t-2l$. By (11), $U_g+E_g\le3h-t-l+3(h-z)$. Compare with $10L,4L$ respectively. Thus
\[
 \Delta_g\ge B[h-4t+2l]_++C[3z-2h-3t+l]_+,\quad
 c_g\le\mathcal K(h,t+l,2t,z).\tag{13}
\]
Lower bounds on the endpoint heights suffice by monotonicity.

\secx{08}{A common phase and the price of shares}
After failure remove jobs below $R$, shortcut between remaining endpoints and connect directly to the depot at each end. Put $s=s_i$, $S=s-e(R)$. The length is at most $S$, with $z\le S$. All internal local minima now occur at real job endpoints. Rebuild the curve. For $R\le v\le z$, endpoint markers are unchanged and the new decrease to the first qualifying peaks satisfies $E'(v)\le e(v)-e(R)$ by shortening the prefixes. Projecting services of height at least $v$ gives a closed tour of length at most $S-E'(v)$. Interior skipped travel can be kept as empty travel. With no internal boundary (13) gives the upper bound $\mathcal K_\circ(S,m(R),H(R),z)=\eta s y_i(R)$.

Let $t$ be constant from each knot $\ell_j$ to the next, continuing the last value forever. Set $F(q)=\int_0^q t(a)\dd a$. With one uniform phase $\theta\in(0,1)$ take boundaries $A\exp(F^{-1}(j+\theta))$ for $j=0,1,\ldots$ up to the first above all peaks, and add $R$. Expected sums use intensity $t(\log(v/A))\dd v/v$ by substitution.
\begin{center}\small
\begin{tabular}{@{}rrrr@{\qquad}rrrr@{}}\toprule
$j$&$\ell_j$&$t_j$&$g_j$&$j$&$\ell_j$&$t_j$&$g_j$\\\midrule
0&0&1.07900&0.931004019541&8&1&0.83711&0.896511500190\\
1&.14&1.07900&0.989165489838&9&1.20&0.83240&0.903156399001\\
2&.275&0.97828&0.933818263411&10&1.45&0.81860&0.898351321163\\
3&.36&0.91401&0.889697269674&11&1.75&0.80440&0.888257901732\\
4&.45&0.90913&0.899681241250&12&2.15&0.80182&0.887518404384\\
5&.56&0.89597&0.905431849661&13&2.75&0.80013&0.886379099351\\
6&.71&0.89009&0.918116681823&14&3.60&0.80011&0.886368294189\\
7&.82&0.87527&0.921007138276&&&&\\\bottomrule
\end{tabular}
\end{center}

For $w\ge A$ put $q=\log(w/A)$ and $S^+(w)=A\exp F^{-1}(F(q)+1)$. The next boundary is uniform over a unit interval in $F$ coordinates. Its mean is $H_0(w)=\int_w^{S^+(w)} t(\log(v/A))\dd v$, extended constantly below $A$. On each knot interval $H_0'(w)=t_j(S^+(w)/w-1)$ almost everywhere. Moving right increases the log width needed for unit mass, so each piece is convex. Chords majorize it. Section 14 verifies $H_0(A)\le h_0 A$, chord slopes at most $\eta_0 g_j$, and final slope $t_{14}(\exp(1/t_{14})-1)$. Interpret each left-continuous share as a closed tail of a positive measure. Equation (6) raises each mass at or above $R$ to its next boundary. Integrating the chord bound and interchanging integrals gives
\[
 \EE Q_i\le h_0 A y_i(R)+\frac{\eta_0}{\eta s}\int_A^{\max(A,z)}
      g\,\mathcal K_\circ(S-E'(v),m(v),H(v),z)\dd v .\tag{14}
\]
For $z\le A$, (8) follows from $\eta+h_0=\alpha$ when $s\le A$. For $s>A$ the excess on the right is $(s-A)(\alpha-\eta y_i(R))\ge0$.

\subsection*{Normalization and common weights}
For $z>A$ divide lengths by $S$ and set
\[
 x=z/S,\quad y=A/z,\quad b=xy,\quad\epsilon=1-x,\quad
 u=v/S,\quad E(u)=E'(v)/S .
\]
Write $M(u),H(u)$ for the mean and larger of the normalized arm markers, $r=m(R)/S$, $r_H=H(R)/S$ using original arguments on the right. Use $K_{x,i}(m,h)=\mathcal K_i(1,m,h,x)$, suppressing $h$ when $h=m$ and suppressing $i$ for bottom weights. Evaluate $t,g$ at $\log(u/b)$. We have
\[
 .885\le g\le.991,\quad g/t\le1.11,\quad (1-B_\circ)g/t\le1.034,\quad
 (2-B_\circ)g\ge\gamma=1.70940.
\]
The integral in (14) has multiplier $(1+\Delta/\eta)/s$. After division by $S$, the increment is at most $1.982(\Delta/\eta)(x-b)$ since $s\ge S$, $g\le.991$ and $\mathcal K\le2S$. On the remaining part only, replace the denominator $s$ by $S$ and use the first-variable slope. As $x-b\le1-b$ and $\Delta(1+1.982/\eta)<\tau$, it suffices for (8) to prove the following inequality with $\Gamma_0$ specified in Section 11.
\[
 \EE C_i^*/S+\int_b^x g K_x(M(u),H(u))\dd u-\int_b^x \Gamma_0(u)E(u)\dd u
        \le(\alpha_0-\tau)(1-b)+bK_x(r,r_H).\tag{15}
\]
Restoring units leaves $(s-S)(\alpha-AK_x(r,r_H)/s)\ge0$ unused. Let
\[
 P(y)=[1-F(\log(1/y))]_+,\qquad W_0(y)=y\exp F^{-1}([F(\log(1/y))-1]_+).
\]
The chance of no internal boundary is $P(y)$. A boundary at $u$ is highest exactly when $u>xW_0$ almost surely. The unit log width property makes $W_0$ nondecreasing. Choose $R_0\in[W_0,1]$. Below $xR_0$ use the band construction, above it the projection. Let $n(u)$ count downward crossings of $u$ on both arms. Total decrease is at most $\epsilon$. Ignore the null set of boundaries at vertices or bends.

\head{The shared rule.}
The bottom block starting at $R$ always uses $(B_\circ,C_\circ)$. For a block with lower boundary $U$ internal to the partition, distinct in meaning from the upper job bound $U_{ab}$, put
\[
 i=\min(9,\lfloor 2F(\log(U/A))\rfloor),\quad
 B_i=10^{-5}w_{\min(7,i)},\quad C_i=(1-5B_i)/2,
\]
\[
             w=(0,1680,5430,5580,7719,7279,8183,8406).
\]
The next lower band uses $j=\circ$ if $i<2$, else $j=i-2$, since the phase index changes by one even across empty bands. The cap is valid by the constant tail. All vehicles use the same $U/A=u/b$. Thus (3) uses one simultaneous comparison per block. The shares (5) and price still use the fixed bottom weights. Choosing those shares after knowing $A$ would invalidate Section 5.

\secx{09}{Band connections and legal depot anchors}
An excursion down from $u$ until the first return to $u$ on an arm is a valley of length $h$ and minimum height $w$. Then $h\ge u-w$. Let $v$ denote the next lower internal boundary, or zero if there is none. The bottom level $R/S$ is not used for $v$. Charge the valley
\[
 r_u(w,h)=a_v(w)+\min(u,2h),\qquad
 a_v(w)=\begin{cases}w&w>v,\\ \max(v,2w)&w\le v.\end{cases}
\]
Start with the fallback $2L$ including twice the real loaded length. Cut empty legs by height. Assign each entire service to its peak band by moving ascending cuts back to the start and descending cuts forward to the end. Keep zero-length port copies in skipped bands. This preserves order and charges each original length once. At the designated peak join both arms into one service.

An empty-leg cut of height $a$ has a depot connection of cost at most $a/2$ through a suitable end of that leg. Paths to actual nodes may be shortcut. This certifies a chain end. Follow the chain up to its first real service port and shortcut everything preceding that port. A chain with no services may be discarded after budgeting. An internal branch to the depot instead requires a real node of this group.

\head{Inside a valley.}
In a $u$ valley the band $[v,u)$ has one more fragment than the number of complete $v$ valleys, allowing zero fragments. At a separating $v$ valley of length $h_v$ bridge along the old path at doubled cost at most $2h_v$, or break and connect an extra chain at doubled cost $v$. Its end facing the break has height at most $v$. Moved cuts can only shorten the bridge. Lower jobs used on a bridge count here as empty travel. With breaks, one further basic charge $v$ suffices since each chain faces some break. With no $v$ valley, charge $w$. The minimum then occurs at a true endpoint in the band or a chain end left by trimming an upper job, since successive services are separated by one direct empty leg.

If there are $v$ valleys but no breaks, the minimum need not be an available node. Force a break in the $v$ valley containing $w$. Both resulting chains have legitimate ends. Including the basic charge the cost beyond the original bridge choices is bounded by
\[
                  v+[v-2h_v]_+\le\max(v,2w).\tag{16}
\]
This follows from $h_v\ge v-w$. For the exterior from the depot to the first $u$ crossing, the first arrival at $v$ gives an end, so charge $v$ plus the same bridge choices. For $v=0$ start at the depot. All remaining lower jobs belong to the bottom band.

\subsection*{Shared endpoint discounts and the top chain}
For every nonhighest boundary $v$ reduce the two exterior basic charges, or their equivalents inside valleys, by $2v-2M(v)$. On each arm with marker below $v$ choose an attaining service. It ascends across $v$ and lies in an exterior part or a $u$ valley containing a complete $v$ valley. If its peak is in the band its start is a real node. If it rises above the band the moved port is the last end of that exterior part or valley. Anchor its chain there. Every other chain has an end facing the distinguished chain across a break. With no breaks this distinguished anchor also eliminates the forced break. The saved amount is at least $v-m_\sigma(v)$ for arm $\sigma$. Each basic charge is used at most once. Empty chains may be discarded after budgeting. Thus a nonhighest boundary costs $2M(v)$ plus the two valley charges, each paid once.

\head{Highest boundary below the cutoff.}
For $u<xR_0$ at the top, bridge or break across its valleys as above. Each chain except the one containing the designated peak has a break facing that main chain. This cost is included in $\min(u,2h)$. The main chain closed by depot legs $t,l\le u/2$ has cost $h_*=x+d\le1$, since legs are bounded by exterior lengths and bridges use old segments. For its block weights $B,C$ put $\beta=3B/2$, $\kappa=C-B/2$,
\[
 D_x(u,m)=[\beta(x-u)-4B(u-m)+\kappa[3x-2-3u+2m]_+]_+ .
\]
Relative to the doubled internal length $2(h_*-t-l)$ the additional cost, including adjustments on other chains, is at most
\[
                       Q_x(u,m)=m-D_x(u,m),\qquad m=M(u).\tag{17}
\]
Indeed take $m_*=\min(m_-(u),m_+(u))$. When attained on the main chain anchor at that true start, or use an end if $m_*=u$. With $L=h_*-t-l+m_*/2$, keep the original closing legs for other comparisons. Equations (3),(11) give
\[
\begin{aligned}
10L-4A_g-B_g&\ge h_*-4(t+l)+3m_*,\\
4L-U_g-E_g&\ge3x-2h_*-3(t+l)+2m_* .
\end{aligned}
\]
Use $t+l\le u$. Combine weight $B/2$ of the second positive part with the first term to cancel $h_*$. Use $h_*\le1$ on the remainder. This yields $D_x$. Since $4B+2\kappa=1-2B\le1$, $Q_x$ is nondecreasing in the marker. If a different chain attains the minimum, charge the main chain at $u$ and change that chain's anchor to save $u-m_*$. Monotonicity of $D_x$ gives (17) again.

\subsection*{Reclosing a shorter peak segment}
There is a second bound for the same weights. In (17) use the smaller of $Q_x$ and
\[
                         m-B(x-m).                                      \tag{17a}
\]
Here and below $B$ is the weight of the group being compared. This bound uses A and B on a subpath. It does not need any priority guarantee for omitted end pieces.

On each arm whose minimum below $u$ is attained in the main chain choose an attaining service and trim the main chain to its true start in arm order. Otherwise keep the old end and temporarily use nominal height $u$. Denote the two nominal heights, sorted, by $s\le t$, their mean by $m'$. Keep the full designated service. The remaining central chain, including the two old or new closing legs, costs $h\ge x$ and the two closing legs have total length $p\le m'$. An end on an empty leg may include the remaining piece up to the first service, still accounted in the internal length. Such an end is not used as a branch. If the cheaper nominal end is a real port, attach the tree there. If both ends are nominal $u$, use an original end. The central connection including load has budget $L=h-p+s/2$.

The discarded tails follow their former chains back to real ports on the central chain. They cost at most twice their internal length. In A first push the odd requirements of tail vertices to their attachments using the tree procedure in Section 2, with the toggled parity then treated on the central cycle. In B use each tail service with its own reverse, double the attaching connections and use the central assignment through the depot. For U and E omit the entire group using the whole tree. Empty or zero pieces can be deleted. For the central comparison $4A_g+B_g\le4L+5h-2p$. Its saving relative to $10L$ is at least $h-4p+3s\ge x-2t+s$, with fallback zero. The extra cost over twice the internal length is at most
\[
 s-B[x-2t+s]_+\le m'-B(x-m').
\]
Indeed $x-2t+s=x-m'-3(t-s)/2$ and $3B\le1$.

For an attaining service in a detached chain change that chain's basic anchor to the true start, saving $u-m_\sigma(u)$. If both arms require this change, they have distinct detached chains since only the main chain crosses the designated peak. The combined refund is $2(m'-m)\ge(1+B)(m'-m)$. No chain is charged two different basic anchors. This proves (17a).

\secx{10}{A potential for integrated valley cost}
Write $c_*=xR_0$. Extend $t$ below $b$ by $t_0$. Consecutive internal boundaries satisfy $v/u\le\lambda_*=.34755$ by Section 14 and monotonicity of $t$. Let $\mathcal V(u)$ denote the valleys on both arms at $u$. We claim
\[
 \int_b^{c_*}\frac{t}{u}\sum_{\mathcal V(u)}r_u(w,h)\dd u
               \le\tfrac32\int_0^{c_*} t\,n(u)\dd u .\tag{18}
\]
Put $a=\exp(1/4)$, $d_*=1/\lambda_*$. For $w>0$ set $q=u/w$, $V=hf(q)+wG(q)$, $f(q)=[1/2-2\log q]_+$, and
\[
 G(q)=\begin{cases}
 (2q-1)\log q-q+1&1\le q\le a,\\
 1-a+q/2-\log q&a<q\le d_*,\\
 1-a+q/2-\log q-\log(q/d_*)&d_*<q\le4,\\
 0&q>4 .
 \end{cases}
\]
Use zero potential for $w=0$. The first three pieces meet continuously. The first increases from zero, the second is minimized at 2 and the third decreases. Exact enclosures give $G(2)>.021974$, $G(4)>.000232$. Thus $V\ge0$ and it may jump down at 4.

Between events $h'=1$ since both crossing points move by half a length unit, and $w$ is fixed. A new valley has zero length at $q=1$. At mergers the lengths add and the smallest minimum survives. Choose a child with this minimum to pay $wG$, while the coefficient of every child's length can only decrease. A valley absorbed into the depot side disappears. This also covers simultaneous events by combining all touching intervals at once. Hence the total potential has no upward jumps.
\[
\begin{array}{c|c|c}
\text{range}&V'&\text{upper bound on }r_u/u\\\hline
1<q<a&3/2-1/q-2h/u&1/q+2h/u\\
a<q<d_*&1/2-1/q&1/q+1\\
d_*<q<4&1/2-2/q&2/q+1\\
q>4\text{ or }w=0&0&3/2
\end{array}
\]
Consequently, almost everywhere on the lifetime of each valley,
\[
 \frac{\dd V}{\dd u}\le\frac32-\frac{r_u(w,h)}u .\tag{19}
\]
In the first two rows $w>v$. In the third $v<u/2<2w$. In the last $a_v(w)\le u/2$. The derivatives follow directly, including $hf'(q)/w=-2h/u$ in row one. Let $\mathcal P$ sum potentials. Below $b$ use only $\mathcal P'\le1.5n$. Initially the potential is zero. Since $t$ is nonnegative nonincreasing, jumps of $t\mathcal P$ are nonpositive. Integrating piecewise gives $\int_0^{c_*}t\mathcal P'\dd u\ge(t\mathcal P)(c_*^-)\ge0$, proving (18). The next lower boundary is determined by $u$ under the common phase, so the same integral covers both charges even when the top uses projection.
\secx{11}{Projection above the cutoff}
For a highest boundary $u\ge xR_0$ impose
\[
                   \epsilon\le .65xR_0\quad\text{or}\quad R_0=1 .\tag{20}
\]
The latter has no projection interval. Write $m=M(u),H=H(u)$. Project all services at or above $u$ in their old order as one group. Retain skipped interior length as an empty-travel upper bound. Build lower connections on the following prefixes.

If an arm has no downcrossing at $u$, stop at the unique upcrossing, retracting to the start in arm order when inside a service. Its endpoint height $a_\sigma$ is the marker on that arm, since each qualifying service starting below $u$ must cross it. Call an arm affected if it has a downcrossing at $u$. In that case stop at the last upcrossing without retraction, at $a_\sigma=u$. Put $\xi=(a_-+a_+)/2$. The two prefixes include every lower job and all valleys at lower boundaries. Their combined length is $\xi+P_f$ where $P_f\le\epsilon$ is total prefix decrease.

\head{Temporary empty legs.}
With next lower internal boundary $v$, apply Section 9 at $v$ and below on the prefixes. On an affected prefix keep each high service, including the part through the final cut, as one temporary empty leg of the adjacent band. Leave zero port copies in skipped bands. On an unaffected prefix ending below $v$, leave its terminal port as a zero final piece of the adjacent band, treating the retracted service as the final ascent. Without $v$ the prefixes belong entirely to the adjacent band. Combine that band on the two arms into one group. Let $L_\ell$ denote its unshortened connection plus load, retaining even empty chains. Charge anchors at half their height and bridges at their length after moving cuts. For $j$ the lower weight index put
\[
 A_j(L,d)=B_j[4L-3]_++C_j[3L-2-3d]_+ .
\]
By (12) save at least $A_j(L_\ell,\delta_\ell)$ where $\delta_\ell\le P_f$. Its slope in $L$ lies in $[0,4B_j+3C_j]\subset[0,1.5]$, and it is nonincreasing in $d$.

\head{An exception.}
Below the adjacent band skipped-service ports remain ends. Within the adjacent band a marker below $v$ can instead be the start of a temporary leg internal to a bridged chain. If this start is an end, use it. Otherwise forgo its discount $g_\sigma=v-m_\sigma(v)$ and pay the full exterior charge. Use zero loss in other cases. No internal branch is allowed at such a temporary point.

\subsection*{A lower bound on the charged chain}
\head{Lemma 5.}
Retain the charged lengths before shortcuts, including empty chains and anchors priced at half their height. With $E=E(u)$ and $g_f=\sum_\sigma g_\sigma$ one can use
\[
              0\le g_f\le E,\qquad L_\ell\ge\xi+P_f-E+g_f .\tag{20a}
\]
Indeed $u-v>.652u>\epsilon$. Before a lost marker the arm cannot have reached $u$, since the subsequent decrease would exceed the full budget. Its job must be the first true qualifying service. A loss requires an earlier attainment of $v$ on that chain. Otherwise the marker would be the initial retracted port or would face a break. Thus at least $g_\sigma$ of descent occurs before the first true qualifying peak. Unaffected arms have no such exception. Their entire prefix decrease precedes that peak and the terminal chain costs at least $a_\sigma/2$.

On an affected arm the continuous portion from first to last ascent through $u$ stays above $v$, again by the gap. It is entirely included in the terminal chain's charged length. A selected anchor below $v$ necessarily occurs before the first ascent through $u$. If the discount is lost or on another chain, use the last break on the left or the first arrival at $v$ for the terminal chain. With $v=0$ start at the depot. From this anchor to the terminal point, half the anchor height plus path length equals half the terminal height plus all descent along that portion. This applies also to empty-leg cuts. The portion between first and last $u$ ascents contains at least the prefix decrease minus the decrease to the first true qualifying peak, since that peak cannot precede the first ascent. When a discount is lost, the earlier attainment of $v$ on this very chain is at or after its anchor. The bridge is intact and any retraction below $v$ still reaches $v$ before descending to the lost marker. This contributes the extra $g_\sigma$ before the first ascent through $u$, disjoint from the preceding portion. Adding proves (20a).

\head{Joint payment.}
Every $v$ valley can still be bridged or broken. Each prefix has an exterior end, and all lower crossings in (18) are unchanged. The projected high tour has length at most $1-E$. Hence
\[
\begin{aligned}
 &\mathcal K_i(1-E,m,H,x)+g_f-A_j(L_\ell,\delta_\ell)\\
 &\quad\le K_{x,i}(m,H)-A_j(\xi+P_f,P_f)
        -(2-B_i)E+g_f+\tfrac32(E-g_f)\\
 &\quad\le K_{x,i}(m,H)-A_j(\xi+P_f,P_f).
\end{aligned}
\]
This saving concerns route length. The term $\gamma E$ in (15) comes separately from the share price.

\subsection*{The two residual costs}
Subtract the default 2, lower-boundary $2M$ charges and lower valley costs. Here and below the top and adjacent coefficients are indexed by $i,j$ as in Section 8.

\head{No downcrossing.}
Both arms are unaffected, $\xi=m$. Let the high segment with direct depot legs to the first and last qualifying service ports cost $x+d$. If the unique upcrossing lies on an empty leg, the radial cost $u/2$ at that cut plus the remaining approach bounds the direct leg. That remaining approach is outside the prefix. An upcrossing inside a service has already been retracted to its true port. The two closing bounds thus add at most $m$ to the original travel. Let the prefixes have combined length $b_0$. Then
\[
 0\le d\le\epsilon,\qquad x+d+b_0\le1+m,\qquad \delta_\ell\le\epsilon-d .
\]
The high segment has descent $d$ because its new radial legs are monotone in arm order. This decrease is separate from the prefixes. Combining (13) at $H\ge m$ with $2b_0$ and the adjacent saving gives
\[
 \begin{aligned}
 N_0(m)&=m-J_x(m),\\
 J_x(m)&=\min_{0\le d\le\epsilon}
 \{B_i(x+d-m)+C_i[x-m-2d]_++A_j(m,\epsilon-d)\}.
 \end{aligned}\tag{21}
\]
Put $r_0=\min(\epsilon,(x-m)/2)$. If $3C_j\ge2C_i-B_i$, use $d=\min(r_0,[\epsilon+2/3-m]_+)$. Otherwise use $r_0$. Until $r_0$ the slope starts with $B_i-2C_i$ and gains $3C_j$ when the adjacent positive part is active. Beyond $(x-m)/2$ it is nonnegative.

\head{At least one downcrossing.}
By Lemma 5 the residual is at most
\[
                 K_{x,i}(m,H)+2(\xi+P_f)-2-A_j(\xi+P_f,P_f).
\]
This increases in $\xi,P_f$ separately. Substitute $P_f=\epsilon$. With one crossing an unaffected arm has endpoint at most $H$, so $\xi\le(u+H)/2$. Otherwise use $\xi\le u$. Put
\[
 A_j^+(\xi)=A_j(\xi+\epsilon,\epsilon)=B_j[4\xi+4\epsilon-3]_++C_j[3\xi-2]_+.
\]
We obtain
\[
\begin{aligned}
 N_1(m,H,u)&=K_{x,i}(m,H)+u+H-2x-A_j^+((u+H)/2),\\
 N_2(m,u)&=K_{x,i}(m)+2u-2x-A_j^+(u).
\end{aligned}\tag{22}
\]
For $N_1$ the larger marker remains shared with the share price.

\subsection*{The load difference in the charged prefixes}
\head{The actual loaded tail.}
Let $W(v)$ sum all actual normalized loads at height at least $v$. For $R/S\le v<u$ the load $W_\ell=W(v)-W(u)$ is the adjacent load when $v$ is the actual lower boundary. For every downcrossing multiplicity,
\[
                   W_\ell\le M(u)-M(v)+P_f. \tag{22a}
\]
On each arm reserve $m_\sigma(v)/2$ before the first true job reaching $v$. If the prefix includes no part of such a job, the prefix itself has length at least $a_\sigma/2\ge m_\sigma(v)/2$. On an affected arm the prefix includes all ascents across $u$ through the last one. The union of ascending intervals of actual jobs reaching $u$ covers $[m_\sigma(u),u]$ below $u$. A job attaining a marker below $u$ suffices. This union does not use the initial reserve since the first job reaching $v$ comes no later. An unaffected arm retracts to its marker and needs no such deduction. Subtract $\xi-M(u)$ and $M(v)$ from the total prefix length $\xi+P_f$. The load left includes every job of the difference, proving (22a). Only the actual prefix decrease is charged.

\head{Two connections to the largest key.}
Let $v$ be the actual preceding boundary including the possibility $R/S$, with $a=M(v)$ and $h'=H(v)$. Write $L=L_\ell$, $D=\epsilon-d$ in the clean case and $D=P_f$ otherwise. Thus $P_f\le D$. If the adjacent group is nonempty, let $k$ be its greatest key. It is its arm's final record. In E always keep $k$ between the remaining two record lists. It fits whether $\omega$ puts it in the increasing or the decreasing list. In U keep all records. Denote the prices of records other than $k$ by $\Pi_o$, summed, and include $k$ in the record descent $Q_r$. Lemma 4 on the two prefixes gives $Q_r+W_N+\Pi_N\le D$, including a run after $k$. Hence
\[
 U_\ell\le1+W_\ell+W_N+2\Pi_N,\qquad
 E_\ell\le1+\Pi_o+2Q_r+2W_N+2\Pi_N.
\]
For a sharper price bound put $\rho=[a-h'/2-D/2]_+$. Every adjacent job starts in arm order at height at least $2a-h'$, and even its other endpoint has height at least $2a-h'-D$. In the contracted graph restricted to this group and the depot the price of $k$ is at least $\rho$. The sum of restricted prices is at most $L-W_\ell$ by the actual connection. Only now allow the other jobs in the block, which cannot increase any price. This gives the first bound below.

Separately take the full tour between its first and last services of height at least $v$. The removed depot approaches total at least $a$ and the larger is at least $h'/2$. Use other groups' jobs, including the whole skipped high interval, as empty travel. The resulting subpath connects the adjacent jobs to $k$ through real endpoints, giving the second price bound by Section 1. Retaining the shorter approach gives an alternative connection to the depot. Thus
\[
 \Pi_o+\Pi_N\le\min\{L-W_\ell-\rho,1-a-W_\ell\},\qquad
 L'=\min\{L,1-h'/2\}
\]
is available as a connection budget including load. The restricted argument also works at $L'$. If the adjacent group is empty, its actual costs are zero and the final savings bounds below remain valid directly, since $a\le m\le1$.

\head{A joint saving.}
For a variable connection budget $l$ define
\[
\begin{aligned}
 F(l,D)&=\max\{0,4l-3,4l-2-2m+2a-2D\},\\
 G(l,D)&=\max\{0,3l-2-3D+\rho,4l-3+a-3D,\\
       &\hspace{39mm}2l-1-m+a-3D\}.
\end{aligned}                                                        \tag{22b}
\]
For $l=L$ or $L'$ these lower bound $10l-4A_\ell-B_\ell$ and $4l-U_\ell-E_\ell$. For $F$ use (12) and also $A_\ell\le l+(1+W_\ell)/2,\ B_\ell\le2l$, with $W_\ell\le m-a+D$ from (22a). For $G$, adding the two displayed route costs gives at most $2+W_\ell+\Pi_o+\Pi_N+3D$. Substitute both price bounds. Finally use $U_\ell\le1+W_\ell+2D$ and $E_\ell\le2l$. Here the load appearing with both signs is the very same tail difference.

Write $B=B_j,C=C_j$. The slope in $l$ of $BF+CG$ is at most $4B+4C=2-6B$. Replacing $L$ by $L'$ thus saves at least $6B(L-L')$ in the residual cost $2L-BF-CG$. In the clean case $L\ge m$. Using $L'$ and returning to the budget $2L$ therefore saves at least
\[
 BF(m,D)+CG(m,D)+6B[m-1+a/2]_+ .
\]
In the other two cases use
\[
 BF(l,D)+(C-C')[3l-2-3D]_++C'G(l,D),
 \qquad C'=\min(C,7B/2).
\]
Its slope is at most $4B+3C+C'\le3/2$, so the payment following (20a) and its $.409E$ remainder still hold. All terms are nonincreasing in $D$ at fixed $l$. Consequently the residual increases in $\xi,P_f$ and the substitutions in (22) apply including these savings.

\subsection*{Transferring the preceding marker once}
Use (21)--(22) with the following additional deductions, with $B,C$ the adjacent weights $B_j,C_j$. Set $l=m$ in case zero, $l=\xi+\epsilon$ with $\xi=(u+H)/2,u$ in cases one and two. Put $X=3l-2-3\epsilon$ and
\[
\begin{aligned}
 f&=[\min(1,4l-2)-2m+2a-2\epsilon]_+,\\
 q&=\max\{0,a-(h'+\epsilon)/2,l-1+a,1-l-m+a\},\\
 D_n&=B f+\widetilde C_n\big([X+q]_+-[X]_+\big)
          +6B\ind_{n=0}[m-1+a/2]_+,\\
 \widetilde C_0&=C,\qquad \widetilde C_1=\widetilde C_2=\min(C,7B/2).
\end{aligned}\tag{22c}
\]
These are the excess savings over $A_j(l,\epsilon)$. In case zero keep the minimization in $d$ and subtract $D_0$ outside it. Indeed $F-[4l-3]_+$ and $G-[3l-2-3D]_+$ are nonincreasing in $D$, the latter by monotonicity of $[X+q]_+-[X]_+$ in both arguments for $q\ge0$. We can lower bound just the excess at $\epsilon$. The notation $D_n$ here denotes a deduction, distinct from order heights.

For a bottom predecessor use $(a,h')=(r,r_H)$. For an internal predecessor one can use $(.286u,.286u)$ if the nonhighest payment $2M(v)$ is raised to
\[
                         1.27M(v)+.73v .
\]
Indeed $h'\le v$. Raising $a$ to $v$ at fixed $h'=v$ increases (22c) by at most $(2B+C+3B)(v-a)\le.73(v-a)$. The expression at equal arguments is nondecreasing, and $v\ge u\exp(-1/t_{14})\ge.286u$ by the density lower bound. At every phase this charge falls on a distinct nonhighest boundary of that vehicle. Equivalently the predecessor map shifts the phase coordinate by one and preserves the intensity measure. Charging all nonhighest boundaries is safe. The change uses no information about the optimal assignment in the program.

\subsection*{Two separate credits for prefix descent}
Set $k_x=\tfrac23[3x-2]_+$, $l_x=\min\{2/3,3x-2\}$ and $c_*=xR_0$.

\head{Share integral.}
For actual markers $H\le u$ and $2m\ge H$. At $u\le k_x$ we have $3x-2-2H+m\ge0$. The second positive part remains active as the first argument moves from 1 to $1-E(u)$, giving slope at least $2-B_\circ+2C_\circ$. Thus from the outset we use (15) with $\Gamma_0(u)=\gamma+.58\ind_{u\le k_x}$ in place of $\gamma$, since $2C_\circ g\ge.58$. This step precedes the relaxation of $H$ to 1.

\head{Route comparison.}
For $n\ge1$ retain $(2-B_i-1.5)E+g_f/2\ge.409E$ in the joint payment after (20a). With no downcrossing take the actual $d$ of Section 11 with direct depot legs. Shortening the approaches to the first qualifying peaks saves $E(u)$, so $d+E(u)\le\epsilon$. For $u\le l_x$, $m\le2/3$, and the second term in $A_j(m,\epsilon-d)$ vanishes for every feasible $d$. $D_0$ in (22c) is also independent of $d$. The second upper-layer positive part stays active throughout $[0,\epsilon]$. Relative to taking $\epsilon$, the true descent saves at least
\[
 (2C_i-B_i)(\epsilon-d)\ge(1-6\cdot .091)E(u)\ge .409E(u).
\]
The corrected $N_0$ and both positive-multiplicity comparisons therefore save another $.409E(u)$ for $c_*\le u\le l_x$. Since $.409t/u\ge.49$ there, the total coefficient after integration may be taken as
\[
 \Gamma(u)=\Gamma_0(u)+.49\ind_{c_*\le u\le l_x}. \tag{22d}
\]
The first credit reduces the share payment, the second reduces the route cost. The same connection is never refunded twice.

\secx{12}{Paying for descent at the previous maximum}
Choose a nonnegative nonincreasing price $p(u)$ equal to $1.5t$ for $u<xR_0$, with $t=t_0$ on $u<b$, including negative arguments. Use (18), and in the upper region subtract $p(u)n(u)$ locally before paying for it globally. We claim
\[
 \int_0^x p(u)n(u)\dd u-\int_b^x \Gamma(u) E(u)\dd u
 \le \Psi=\max_{0\le q\le x}\left(\int_{q-\epsilon}^q p(u)\dd u-
                    \epsilon\int_q^x\Gamma(u)\dd u\right).\tag{23}
\]
Group descending length elements, measured in height units on each arm separately, by the largest previous height, capped at $x$. There are only finitely many groups. For a group at $q\ge b$ of total decrease $l_q$, all its elements precede the first true qualifying peak at every $u>q$. This gives the credit $l_q\int_q^x\Gamma(u)\dd u$. After $j$ units of this group's decreases the height is at least $q-j$. Portions above $x$ need no positive charge. Its total positive charge is thus at most $\int_0^{l_q}p(q-j)\dd j$. For a group below $b$ use $q=b$ in the maximum, since its rate is bounded by $1.5t_0$ and the basic credit is available above $b$.

The integrand is nondecreasing in $j$, so using $\epsilon$ instead of $l_q$ increases the average. The maximum net average is nonnegative by $q=x$ and the total decrease is at most $\epsilon$. This proves (23), with zero directly when $\epsilon=0$.

\secx{13}{The continuous inequality and two analytic regions}
\head{One marker function.}
Change variables to $v=u/x$ and write $m(v)=M(xv)$, evaluating $t,g$ at $\log(v/y)$. Then $m$ is nondecreasing, $0\le m(v)\le xv$, $r\le\min(b,m(v))$, $r_H\le\min(b,2m(v))$. In the lower region put
\[
 I_{\mathrm{low}}=(t/v)Z+xgK_x(m),\quad
 Z=\begin{cases}1.27m+.73xv&v<W_0,\\ Q_x(xv,m)&W_0<v<R_0.\end{cases}
\]
Here $Q_x$ includes (17a). Set $\widehat N_n=N_n-D_n$ at the true markers using (22c).
The second case uses the weights of the block starting at $xv$. All terms use the same marker. Its value cannot be reselected independently at different heights.

For $v\ge R_0$ take the maximum $I_{\mathrm{top}}$ of
\[
 \begin{aligned}
 I_0&=(t/v)\widehat N_0(m)+xgK_x(m),\\
 I_1&=\max_{m\le H\le xv}\{(t/v)\widehat N_1(m,H,xv)+xgK_x(m,H)-xp(xv)\},\\
 I_2&=(t/v)\widehat N_2(m,xv)+xgK_x(m)-2xp(xv).
 \end{aligned}\tag{24}
\]
Only after bounding the deduction uniformly in Section 14 do we enlarge the upper limit on $H$ to 1. We subtract only twice for multiplicity at least two since $p\ge0$. Boundary intensity becomes $t\dd v/v$, but the price differential becomes $xp(xv)\dd v$. Start with route budget 2, replacing it by $K_x(r,r_H)$ with probability $P(y)$, then subtract the right side of (15) to obtain $\mathcal B+\tau(1-b)$. A sufficient condition is
\[
 \begin{aligned}
 \mathcal B&=-(\alpha_0-2)(1-b)+(b-P(y))(2-K_x(r,r_H)),\\
 \mathcal B+\Psi&+\tau(1-b)+\int_y^{R_0}I_{\mathrm{low}}\dd v+\int_{R_0}^1I_{\mathrm{top}}\dd v\le0.
 \end{aligned}\tag{25}
\]

\head{A short-peak region.}
Write $L$ for the left side of the inequality in (25) without $\tau(1-b)$. For $x\le.2$ use $R_0=1$. Here $K_x(m)\le2-B_\circ$, $Z\le xv(1+\ind_{v<W_0})$, and $t_0+.991(2-B_\circ)<3$. If the unit mass has not been reached then $W_0=y$. Otherwise $W_0\le.34755$ by the spacing bound in Section 14. Hence
\[
 \int_y^1 I_{\mathrm{low}}\dd v\le3x(1-y)+.376x .
\]
Use $0\le2-K_x(r,r_H)\le1$, $P\ge0$ and $\Psi\le1.619(1-x)$ to obtain
\[
 L\le-1.983+2.983xy+3x(1-y)+.376x+1.619(1-x)
 =-.364+1.757x-.017xy<-\tau.
\]

\head{A short integration interval.}
For $y\ge.95$, put $\delta=1-y$. Every boundary is highest and the first density applies. We have $i=0,j=\circ$, $P=1-t_0\log(1/y)$, $g_0\le.932$, $t_0/v\le1.136$, and $b-P\le.136\delta$ by integration. Therefore
\[
 \mathcal B+\Psi\le-.364\epsilon-(1.983x-.136)\delta .
\]
If $x\le.8$, use $R_0=1$, $Z\le m$ and $I_{\mathrm{low}}\le3x$ as above. Then $-L\ge.364\epsilon-1.153\delta\ge.06(\epsilon+\delta)$ since $4\delta\le\epsilon$.

If $x>.8$ choose $R_0=y$, which satisfies (20), and $p=1.5t_0$. We can drop all $D_n\ge0$. From (21) with $0\le d\le\epsilon$ and $B_0=0$, $C_0=1/2$ for the upper block,
\[
 J_x\ge J_1-(1.5+3C_\circ)\epsilon,\qquad
 K_x(m)\le K_1(m)+3C_\circ\epsilon .
\]
Here $J_1=(1-m)/2+A_\circ(m,0)$ and $K_1=2-m-(B_\circ+C_\circ)(1-m)$. Checking $0,2/3,3/4,1$ gives $1.136[m-J_1]_++ .932K_1<1.76$ by convexity on each piece. As $1.136(1.5+3C_\circ)+.932(3C_\circ)<4$, we obtain $I_0\le1.76+4\epsilon$. The diagonal bounds $K_x,K_{x,0}\le1.8$ follow at $m=0$ and $x=.8$. Also $H+K_{x,0}(m,H)\le2$. Thus
\[
 \begin{aligned}
 I_1&\le1.136(1.2)+.932(1.8)-1.618(.8)<1.76,\\
 I_2&\le1.136(1.8)+.932(1.8)-2(1.618)(.8)<1.76.
 \end{aligned}
\]
It follows that $-L\ge(.364-5.983\delta)\epsilon+.087\delta\ge.06(\epsilon+\delta)$. Since $1-b\le\epsilon+\delta$, both cases prove (25), including the limiting corner.

\secx{14}{The rational certificate}
It remains to cover $[.2,1]\times[0,.95]$, using zero only as an enclosing endpoint. Each row gives $[c,d]\times[l,h]$, a cutoff candidate, price parameter $\mu$, two maximum mesh widths, and two cost upper bounds. From the endpoints compute $P^-\le P(l)$ and $W^+\ge W_0(h)$. Take $R_0$ to be the larger of the cutoff and $W^+$. Verify $R_0=1$ or $.65cR_0\ge1-c$. If $R_0>W^+$ require $dR_0\le.61$. Use $1.27m+.73xv$ through $W^+$ since $Q_x\le m$. These choices can be made per vehicle after failure.

\head{Elementary enclosures.}
Compute $F$ at knots and invert it exactly by linear pieces. Enclose exponentials of knots, $F^{-1}(1+F(\ell_j))$, and $F^{-1}(a/2)$ for $1\le a\le9$. Sum products of constant densities and differences of exponential endpoints for $H_0/A$. An upper difference divided by a lower abscissa difference and by $\eta_0$ certifies each $g_j$. The first implementation evaluates $\exp(z/8)$ through degree 23, bounds the tail by a geometric series and squares three times, with scale $10^{12}$. In the varying Horner evaluation for $z\le5$ round up each step and add one unit before squaring. Beyond that range the last unit of mass is in the constant tail, giving $\exp(-1/t_{14})$ for the transition ratio.

For a logarithm divide by powers of two until $1\le a/b\le2$. With $r=(a-b)/(a+b)$ use $2\sum_{j=0}^{11}r^{2j+1}/(2j+1)$ and error at most $2/(25\cdot3^{25}(1-1/9))<1/120000000$. In these units $\log2$ is between $83177661$ and $83177662$ by the longer series. The second input check uses exponentials through degree 66 and odd logarithm terms through degree 45. Its integration routine uses odd terms through degree 25. Monotonicity of $W_0$ permits endpoint enclosures.

The ratio of consecutive boundaries is at most $\lambda_*$ because the first unit window has the smallest log width. The tail density similarly gives $\exp(-1/t_{14})>.286$. Exact arithmetic gives
\[
 \exp(F^{-1}(1))\lambda_*>1,\quad
 \exp(1/4)<1.284026,\quad \exp(.694)>2,\quad
 \exp(1.715742)>16\lambda_* .
\]
Thus $G(4)=3-\exp(1/4)-\log(16\lambda_*)>.000232$. Rounding $\lambda_*$ up to $.348$ here would lose the sign.

\subsection*{Breakpoints, the price maximum and the base}
Use breakpoints $l,h,W^+,R_0,1$ and inward-domain points among lower enclosures of $l e^z$ and upper enclosures of $h e^z$ at knots $z=\ell_j$ and half-mass switches $z=F^{-1}(a/2)$. Subdivide additionally near $(3c-2)/d$ and at $W^++a/60<R_0$ for positive integers $a$. Collect all possible density and coefficient indices on each interval. Denote density bounds by $T^-,T^+$, the upper price coefficient by $g^+$, top weight bounds by $B^-,B^+$ and adjacent ones by $b^-,b^+$. Put $C^-=(1-5B^+)/2$, $c^-=(1-5b^+)/2$.

\head{Bounding (23).}
Above $R_0$ choose
\[
 p(xv)=\min\{p_*,\,\mu+\gamma[c(1-v)-(1-c)/2]_+\}
\]
where $p_*$ is 1.5 times the smallest possible density just to the left of $R_0$, and $0\le\mu\le p_*$. This joins the lower price nonincreasingly. Write $q=xz$ in (23) and average over the decrease. The relative argument $z-j(1-x)/x$, $0\le j\le1$, is nondecreasing in $x$ and the basic credit is $\gamma x(1-z)$. The maximum net average is nonnegative. So use $x=c$, replacing the lower-part price by its largest version at $y=h$. Round step locations, $cR_0$ and the two corners of the descending ramp to the right. A delayed switch keeps an upper envelope. Include zero, $c$, all these points and their translates by $1-c$. On each piece the objective is at most quadratic. Strict concavity is possible only when the right endpoint is on the ramp and the left endpoint on a constant part. One routine solves the derivative for neighbouring grid points, the other uses endpoint values and curvature. Both integrate the extension to negative heights.
\head{Two further breakpoints.}
Put $q'=cz$, $e=1-c$ and, with rounding in units of $1/D$ for the current calculation, take
\[
 A_*=\left\lfloor\tfrac23[3c-2]_+\right\rfloor_D,\quad
 B_*=[\min\{2/3,3c-2\}-(d-c)]_+,\quad T_*=\lceil cR_0\rceil_D .
\]
A lower bound on the credit per unit decrease is
\[
 \gamma(c-q')+.58[A_*-q']_++ .49[B_*-\max(q',T_*)]_+ .
\]
Indeed $k_x-xz$ is nondecreasing where $k_x$ is positive. For the last term use $l_x\ge l_c$ and $x\max(z,R_0)\le c\max(z,R_0)+(d-c)$. We only needed the derivation for $q\ge b$ and can enlarge the maximization to $z\in[0,1]$. Add $A_*,B_*,T_*$ to the breakpoints. When the right argument is on the ramp and the left one constant, add $e$ times the applicable value in $0,.58,.49,1.07$ to the derivative. The first routine tries all four. The other uses the actual endpoints of each piece.

\head{Base term.}
Let $m_0$ be the first sampled upper marker, or $d$ without upper intervals. Write $b_*^+=dh$ rounded up, $\zeta=b_*^+-P^-$. If $l\ge.348$ use rounded-up $dl$ instead of $dh$ in $\zeta$, since there $P'=t/y\ge1$. Use $b_*^+$ in the first term of $\mathcal B$. For $\zeta\ge0$ majorize the second by
\[
 \zeta(2-K_d(\min(m_0,b_*^+),\min(2m_0,b_*^+))).
\]
For negative $\zeta$ use $\zeta(2-K_c(0))$. These follow from monotonicity in each argument.

\subsection*{Affine bounds for the lower integral}
Here $m\le\min(dv,m_0)$. On $W^+<v<R_0$ put
\[
 \beta^-=1.5B^-,\qquad
 \kappa'=\min\{(1-6B^+)/2,(1-4B^+-1.034dR_0)/2\}.
\]
The latter is nonnegative and may be rounded down. In (17) use $\beta^-(c-dv)$, $-4B^+(dv-m)$ and $\kappa'[3c-2-3dv+2m]_+$ inside the saving. These changes decrease the saving at the actual marker by $x-u\ge0$, $u-m\ge0$. The relaxed $Q$ has marker slopes at least $1.034dR_0$. Since $(1-B_\circ)(g/t)xv\le1.034dR_0$, the full integrand with the true density and price is nondecreasing in $m$ even under linear extension. This is also true on the nonhighest branch. We may thus substitute either $dv$ or $m_0$, before enclosing the separate coefficients.

For each marker cell $[a_0,a_1]$ split the lower intervals again near $\bar m/d$ for cell midpoint $\bar m$. Use $m=dv$ on the left and $m=m_0$ on the right, always using $dv$ on a piece starting at zero. The midpoint chooses a support valid throughout the cell. On a piece $[i,j]$ put
\[
 V=d(j-i),\qquad L=\log(j/i),\qquad
 Y=\int_i^j m\,\dd v/v=V\ \text{or}\ m_0 L .
\]
At zero no logarithm is needed. Integrate $dg^+K_c(m)$ using the average affine marker and lowering each subtracted positive part to zero or its affine argument, fixed for this piece and cell. For the nonhighest case add at most $T^+(1.27Y+.73V)$.

Otherwise upper-bound the route part before multiplication by the density by any one of the lines
\[
 m,\quad m-B^-(c-m),\quad m-\beta^-(c-dv)+4B^+(dv-m)-\sigma(3c-2-3dv+2m),
 \quad \sigma=0,\kappa'.
\]
Replace $m,dv,1$ by $Y,V,L$ to integrate against $\dd v/v$. Multiply by $T^+$ and add $(T^+-T^-)(\beta^-c+\kappa'[3c-2]_+)L$ to cover negative values, using the lower bound at marker zero.

Extending the integral down to $l$ adds the artificial nonhighest branch on $[l,y)$. Its relaxed value is at least $cgK_c(0)\ge1.30c$, or $1.46c$ if $le^{\ell_1}\ge h$. The base enlargement also adds at least $1.983d(h-y)$. Deduct $1.30c(h-l)$ or $1.46c(h-l)$ accordingly.

\subsection*{Finite candidates for the upper integral}
For $i\le v\le j$ allow $0\le m\le dv$. In (24) enlarge $xg$ to $dg^+$ and take $x=c$ elsewhere, $e=1-c$, $u=cv$. Replace top and adjacent coefficients separately by $B^-,C^-,b^-,c^-$ in route savings, keeping the fixed bottom coefficients in share prices. In (22) the $x$ slopes are at most $-(2-v)(1-2b^-)$ and $-(2-2v)(1-2b^-)$ including the first adjacent positive part. The kernels are nonincreasing and $J_x$ nondecreasing since the feasible interval shrinks and costs at fixed descent increase. Use $-cp$ for $-xp$.

\head{No downcrossing.}
Write $w=c-m$, $q=m-2/3-e$. The relaxed $J_c$ equals $B^-w+b^-[4m-3]_+$ plus
\[
 \max_{0\le r\le C^-,\ 0\le k\le3c^-}\{rw+kq+e\min(0,B^--2r+k)\}.
\]
Choose subgradients of both positive parts in (21), then minimize their affine support on $[0,e]$. At the minimizing descent, subgradients exist with zero total slope or inward nonnegative directional derivative, giving equality. Thus check the corners and intersections of $2r-k=B^-$ with the sides. For $m>c$ keep $B^-(c-m)$ negative and allow descent zero. This is a lower bound since the true $x-m$ is nonnegative. The ordering changes among $0,e,w/2,-q$, the first adjacent kink and the share kernel yield marker knots
\[
             3c-2,\quad 2/3,\quad 2/3+e,\quad 3/4,\quad10/3-3c,\quad c .
\]
If a cell's right end is at most $di$, use linear interpolation in the cell. Otherwise relax from the smaller of its left end and $di$ to $dv$. Check the fixed left end, all possibly included knots and the moving upper end $dv$. There use a single lower support in each subtracted maximum.

\head{Positive multiplicity.}
Maximizing $I_1$ in $H$ requires only
\[
 m,\quad 1,\quad(1+2m)/3,\quad(3c-2+m)/2,\quad
          3/2-2e-cv,\quad4/3-cv.
\]
Discard a candidate only if it cannot enter $[m,1]$ anywhere in the cell. Extend its affine rule over the cell. Support each subtracted positive part by zero or its argument. For $I_2$ no larger marker is needed. In $p$ replace the positive part by a support before capping. The resulting concave function is bounded below by the chord through its ends.

\subsection*{Uniform bounds on the adjacent deductions}
First allow $r/b\in[0,1]$. One may instead take the largest of three complete recursions on $[0,.5],[.5,.78],[.78,1]$. In each fixed range $[p,q]$ use $m'=\min(m_0,\lceil q b_*^+\rceil)$ instead of $m_0$ in both arguments of the nonnegative base term. Indeed $r\le m'$ and $r_H\le2r$. Include the cap as a marker knot. When $y=0$ handle the product directly. The choices are analytic and fixed for each full recursion.

Take the deductions (22c) before relaxing $x$ in (24). On an integration interval $[i,j]$ use $U=ci,V=dj,e=1-c,g_0=1-d$. Here and in this paragraph round lower endpoints down and upper endpoints up. For an internal predecessor take $a_*=.286U,\rho_*=(a_*-e)/2$. For a bottom predecessor use $a_*=pcl$ and $\rho_*=a_*-(\min(dh,2qdh)+e)/2$. The switch occurs at $v=y\exp(F^{-1}(1))$. If both are possible take separate minima.

Let $m_-,m_+$ bound a marker cell. In the moving case for $I_0$ extend the left end down to the lesser of it and $di$, and use $dj$ on the right. For type zero lower bound $f,X,q$ by
\[
\begin{aligned}
 &[2a_*-2e+\min(1-2m_+,2m_--2)]_+,\quad 3m_--2-3e,\\
 &\max(0,\rho_*,a_*+m_--1,1-2m_++a_*).
\end{aligned}
\]
Use $3b^-[2m_-+a_*-2]_+$ for its last payment. For types one and two put $w=(U+m_-)/2,U$, respectively. With true markers in the substituted argument of (22c), $w\le\xi\le V$. Use the bounds
\[
\begin{aligned}
 &[\min(1-2m_++2a_*-2e,4w-2-2m_++2a_*+2g_0)]_+,\quad 3w-2,\\
 &\max(0,\rho_*,a_*+w-1+g_0,1-V-m_++a_*-e).
\end{aligned}
\]
Insert these in (22c) with $b^-,c^-$ in place of $B,C$. This works because the difference of positive parts is nondecreasing in both displayed arguments. Multiply by $T^-/j$, rounding the result down. Take this constant off the relevant cost at every corner. Relaxing the remaining candidate over $H$ and maximizing it now requires no new $H$ knots. The correction is constant throughout the cell and does not change the interpolation error.

\subsection*{Interpolation and the ordered recursion}
At fixed marker endpoints every supported candidate with either density bound is $a/v+b_1+b_2v$. Taking both density bounds is equivalent to choosing the sign at each vertex. In all cases $a\ge-1.08$. For $I_0$, using descent zero in (21) costs at most $1/2$ per original group. A moving support still majorizes its marker-zero value at $v=0$. The constant in Section 14 has no reciprocal term. 
For $I_2$, $K_{c,i}(m)\ge1$ on $[0,1]$ and the adjacent subtraction at zero is zero or negative. For $I_1$ evaluate the affine candidate at $v=0$. With $H\ge m$, $H+K_{c,i}(m,H)\ge1.5$. The fourth candidate even if extended below $m$ has first argument at most $1.5$ and second zero, since a retained one has $3c-2\ge0$. Moving candidates there exceed $.712$ by $e\le13/33$ from (20), so the first argument is below $.864$ and the second nonpositive. For all $H\le1.5$ the adjacent subtraction there is at most $.091(1.58)+.5(.25)<.27$. Thus every numerator at zero is at least $-1$ before multiplying by $t_0=1.079$. Replacing subtractions by lower supports preserves this bound.

The chord minus the function is $a(v-i)(j-v)/(ijv)$. Add $1.2(j-i)^2/(4i^3)$ to the interpolant, or use $1.125$ instead of $1.2$ in the second calculation. Maximize at each vertex over candidates and adjacent marker cells. The resulting bilinear interpolant majorizes every candidate.

\head{Common sampling and rounding.}
With a fresh draw independent of the phase used to choose boundaries, on each upper interval $[i_s,j_s]$ sample $v_s=i_s+\theta(j_s-i_s)$ with one common uniform $\theta$. The expected weighted sum equals the integral and $m_s=m(v_s)$ are ordered. The base and lower integral bounds hold with $m_0=m_1$ for every sample. Use a common marker grid on $[0,d]$ containing the knots and both base truncations. In a cell $[a_0,a_1]$ round to the right endpoint with probability $(m_s-a_0)/(a_1-a_0)$ using the same uniform draw for all $s$. The resulting indices remain ordered. The lower support is affine in $m_1$ and the base upper bound convex between truncations. This rounding realizes the required interpolation in expectation. Permit one grid point strictly beyond the rounded-up $dj_s$ since rounding can leave the original range.

For each ordered string the interpolated sum is a convex combination of two endpoint sums. Bound each by its own ordered maximum and integrate, obtaining half of each. With $D_0$ the initial vector and $P_s(r)$ the relevant endpoint bound, compute on each side
\[
 D_s(k)=\max_{r\le k}\{D_{s-1}(r)+(j_s-i_s)P_s(r)\}.
\]
Restrict $r$ by the stated cap. Add the integrated interpolation errors and $\Psi$. If the upper region is empty take $m_0=d$.

\secx{15}{Exact arithmetic and the conclusion}
\head{Rounding.}
The first scale is $D=120\,000\,000$. Integers represent multiples of $1/D$. Multiplication and division use directed mathematical floor and ceiling also for negative numerators. In Section 14 take upper bounds on $V,Y$ and lower bounds on $cL,(3c-2)L$. Each selected integrated plane has nonnegative $Y$ slope. Include both neighbouring grid integers around the half truncation $b_*^+/2$. Its truncation slope is at most two and the multiplier at most one. The first implementation adds four units to the base, the second twelve at six times the scale.

The first routine evaluates dual supports with exact coefficient denominators. The second selects them from the minimizing branches of (21). At a moving upper marker an upward error below a unit is covered by five units for $m-J_c$ (four in the second calculation) and two for the share kernel. The absolute slopes are bounded by $1+.091+.5+2+4(.091)<4$ and one respectively. A candidate $H$ rounded down differs by less than two units. Each supported kernel is nonincreasing in $H$ and the adjacent subtraction is lower bounded. Add four units to the numerator to cover the explicit positive terms. Use lower price endpoints. In the rank calculation the distance to an adjacent grid point is below a unit and curvature at most $\gamma$. The first computation adds two units. The second bounds the exact quadratic vertex error in its doubled integral numerator. Signed overflow checking is enabled with 64- and 128-bit integers.

\head{Finite certificate.}
Put $Q=120\,000\,000$. A row has integer endpoints $(c',d',l',h')=Q(c,d,l,h)$. Its two upper bounds on $L$ are $v_1/Q$ and $v_2/(6Q)$. We check three separate conditions.
\begin{enumerate}
\item Enclose the elementary functions as in Section 14 and check the admissibility conditions for each row. For example $W^+\ge h$ and
$F(\log(1/h))-F(\log(W^+/h))\le1$
certify the predecessor bound without inverting $F$ numerically.
\item Recompute the ordered maxima and integrals in Section 14 with outward rounding. The second implementation has separate elementary enclosures, supports, integration, price maximization and recursion. It uses the same partition and the same analytical inequalities. Both runs use enclosed $P^-,W^+$, which are also checked separately.
\item Add $+1,-1,-1,+1$ at each row's lower left, lower right, upper left and upper right corners. The result must be the corresponding four signed corners of the domain. Cumulative summation in both coordinates recovers the indicator sum on every open cell. The finite union of closed boxes also contains the boundary by closure. For every row require
\[
             10^6 Q\max(6v_1,v_2)+228(Q^2-c'l')\le0 . \tag{26}
\]
Since $b\ge c'l'/Q^2$, this bounds $L+\tau(1-b)$ by zero under either calculation.
\end{enumerate}
The rectangular part has $325\,837$ rows of total area $19/25$. The following minima of $-v_1/Q-\tau(1-cl)$ and $-v_2/(6Q)-\tau(1-cl)$ use the lower left corners. Here $c,l$ are unscaled.
\begin{center}\small
\begin{tabular}{@{}crrrrcl@{}}
\toprule
$j$ & $c'$ & $d'$ & $l'$ & $h'$ & $v_j$ & $\min\,\mathrm{margin}$\\\midrule
1 &118087500&118125000&11137500&11175000&$-4144$&$61421/15360000000000$\\
2 &84750000&84900000&6000000&6150000&$-26646$&$1681/4800000000$\\
\bottomrule
\end{tabular}
\end{center}
In the supplementary CSV files the first eight fields encode $c',d',l',h'-l'$, the cutoff, $\mu$ and two mesh widths, all in units of $1/Q$. A blank copies the value above, except that a blank lower ordinate uses the previous upper ordinate. Each file starts afresh. The last two fields are $v_1,v_2$. The short checker verifies coverage and (26). Reconstructing the first column from the input parameters also requires running the cost evaluator.

\head{Conclusion of the proof.}
Together with Section 13 the certificate proves (25). Equations (18), (20a)--(24) use each vehicle's descent only within the stated budgets. Thus (15) gives (8), including the incremental share price in (14). Sum over active vehicles and use (7). This contradicts (6) after expectation over the common phase. Indeed the right side of (6) strictly exceeds its left side for every partition and there are finitely many relevant indices for a fixed instance. Lemma 2 and backtracking now give the claimed schedule. The running time is established next. \hfill$\square$

\secx{16}{Deterministic implementation and bit complexity}
Let $n$ be the number of jobs, $m\le n$ the number of positive heights, and $k$ the number of vehicles. Fix the input order for all ties. Restrict the distance matrix to the depot and service endpoints after reading it. Clear the denominators of the distances and speeds by a common multiplier, which preserves all completion times. Use integer shortest paths and minimum-weight perfect matching in general graphs~\cite{edmonds}. In E split the depot into a source and a sink, add a zero-cost bypass of capacity equal to the block size, and send that many units. The bypass carries exactly the unused units. B uses a source and sink for its supplies and demands.

Both initial networks are acyclic. Send one unit at a time on a shortest residual path, found by Bellman--Ford with a breadth-first search on tight arcs. The zero flow is optimal at value zero. An optimal flow has no negative residual cycle. Any unit increase differs by a residual path and cycles after cancelling common arcs, so a shortest path preserves optimality. This proves integrality and handles the negative costs. B has $O(n^2)$ vertices and arcs and E has $O(n)$ vertices and $O(n^2)$ arcs for each of at most $n+1$ orders. These bounds give $O(n^5)$ arithmetic operations per block for the flows in total. The two matchings have $O(n)$ vertices and admit polynomial algorithms. Standard cubic weighted blossom implementations suffice. The other operations, including expansion, traversal and sorting, are polynomial as well.

Each decision takes $O(m^2 n(n+k))$ elementary operations with all orders retained. For integer speeds put $L_0=\operatorname{lcm}_i\lambda_i$. Every fixed split has completion time on the $1/L_0$ grid. Binary search for the least feasible integer $L_0M$, using the single full block on the fastest vehicle for an upper bound. If a real $M$ is feasible, rounding it down to this grid is feasible for the same split. The common multiplier and $L_0$ have bit lengths bounded by sums of input bit lengths. All stored costs are sums of polynomially many scaled integers or products and quotients of such values of polynomial bit length. In particular shortest simple residual paths have polynomially many edges, capacities are at most $n$, and order comparisons use exact cross multiplication. The matching subroutine has polynomial bit complexity on integer weights. Thus the search and the algorithm are polynomial in the binary input length even for arbitrarily disparate speeds.

\Needspace{10\baselineskip}
\section*{AI assistance and provenance}
OpenAI's ChatGPT and Codex contributed to the discovery of key proof ideas and the development and review of the arguments. The manuscript was drafted primarily with these tools. Codex also helped implement and test the routing algorithm, construct and check the numerical certificates, and formalize selected lemmas. The author has reviewed the overall proof strategy and considers it sound, but has not personally checked every detail.

\head{Scope of verification.}
The proof combines mathematical arguments with a finite rational calculation. In Coq 8.20.1 we proved the prefix and rounding arguments of Lemma 2 under explicit scalar hypotheses, several arithmetic implications, and the soundness of a rectangular partition checker for scaled rational points. Running the extracted OCaml checker on all 327,424 original leaves verified the subdivision and both adjusted inequalities for the supplied cost columns. The cost bounds were computed separately. The graph constructions, charges across bands, continuous integration, derivation of the cost bounds, correspondence with the implementation and bit complexity lie outside this formalization. There is no end-to-end formal proof of Theorem 1.

\head{Verification materials.}
The Coq sources, data and reproduction scripts are available at
\href{https://github.com/taozi7/mmhwd-verification/tree/8dcee49bb2fcd3657aeb04491431bd1c0fea0006}{\nolinkurl{github.com/taozi7/mmhwd-verification}}
(\href{https://github.com/taozi7/mmhwd-verification/tree/8dcee49bb2fcd3657aeb04491431bd1c0fea0006}{commit \texttt{8dcee49bb2fc}}).

\end{document}